\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.92in,bottom=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Eric Dwares},pdftitle={The covering number C(17,9,4) is 28}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\begin{document}
\begin{center}
{\LARGE The covering number $C(17,9,4)$ is $28$\par}
\medskip
{\large\href{https://orcid.org/0009-0003-5827-8056}{Eric Dwares}\par}
\smallskip
{\small 21 December 2026\quad$\cdot$\quad Version 1.0}
\end{center}
\begin{center}\textbf{Abstract}\end{center}
\vspace{-.6em}
\begin{quotation}
\noindent
We prove that 28 nine-element blocks are necessary and sufficient to
cover the quadruples on 17 points. With 27 blocks, the link of a
minimum-degree point would contain at least eleven points with unique
incidence patterns. Seleznow's classification permits at most eight.
We also verify this bound directly for the parameters needed here.
\end{quotation}

\section{The obstruction to 27 blocks}
Let $C(v,k,t)$ be the least number of $k$-subsets (blocks) of a $v$-set
that cover every $t$-subset. The cited snapshot of the La Jolla Covering
Repository~\cite{lj} records $27\le C(17,9,4)\le28$ and credits the upper bound to
Rade Belic in 1997. See also Gordon and Stinson~\cite{gs}.

\begin{theorem}
$C(17,9,4)=28$.
\end{theorem}
\begin{proof}
Section~\ref{upper} gives a covering with 28 blocks. Suppose 27 suffice,
padding with repetitions if necessary. Count block positions throughout.
Each triple needs at least $\ceil{14/6}=3$ blocks to cover the fourteen
possible fourth points. Counting triples through a pair, then pairs
through a point, gives the pair multiplicity and degree bounds
\[
 \lambda(u,v)\ge\ceil{15\cdot3/7}=7,\qquad
 d(u)\ge\ceil{16\cdot7/8}=14.
\]
Since $27\cdot9=17\cdot14+5$, at least twelve points have degree
fourteen. Call them \emph{minima}. Every minimum meets each other
point exactly seven times, since $14\cdot8=16\cdot7$.

Following the minimum-degree link method of Gippini Requeijo~\cite{agr},
fix a minimum $x$ and delete it from the fourteen blocks containing it.
The resulting \emph{link} consists of fourteen eight-sets, called rows,
covering every triple on the other sixteen points. The \emph{support} of a point is the set of seven row
positions containing it. A point is a \emph{singleton} if its support
occurs just once.

\emph{Every other minimum is a singleton.} Indeed, if a minimum $y\ne x$
shares its support with $z$, all seven blocks through $x,y$ contain $z$.
Each pair among $x,y,z$ contains a minimum, so no such pair occurs
elsewhere. Each of the three points needs at least seven further
blocks, and each further block contains at most one of them. This
requires at least $7+3\cdot7=28$ blocks. We used only $d(z)\ge14$.
Thus the link has at least eleven singletons.

\emph{The link has at most eight singletons.} Each link pair needs
at least $\ceil{14/6}=3$ rows. Even after duplicate rows are dropped,
each point still needs $\ceil{15\cdot3/7}=7$ rows. Thus the $16\cdot7$ incidences require all fourteen rows. Seleznow's classification~\cite{bs}, building
on Zarco~\cite{az}, bounds the number of distinct supports by twelve
for fourteen $4q$-sets covering the triples on $8q$ points. Here $q=2$.

At any point the sum of the link pair multiplicities in excess of
three is $7\cdot7-15\cdot3=4$. A partner with the same support uses
all four units. If there are $s$ singletons, the remaining $16-s$ points come
in pairs. Counting supports
gives $s+(16-s)/2\le12$, hence $s\le8$. This contradicts $s\ge11$.
\end{proof}
\newpage
\section{A direct verification of the link bound}
The following finite proof can replace the appeal to the general
classification in Section~1.
\begin{lemma}\label{lem}
If fourteen eight-sets cover the triples on sixteen points and each
point occurs seven times, at most eight points are singletons.
\end{lemma}

\begin{proof}
If there are no singletons we are done. Otherwise mark one, say $y$. Split the rows into the seven
through $y$ and the seven avoiding it. For the remaining fifteen points
write $A_i,B_i\subseteq\{0,\ldots,6\}$ for the supports in the respective
halves. Each row of $A$ has size seven after deleting $y$, and each row
of $B$ has size eight.

Each pair in the link occurs at least three times, since its rows
must cover fourteen other points six at a time. Hence $|A_i|\ge3$.
Equality $|A_i|=7$ would duplicate the support of $y$. We obtain
\[
  3\le |A_i|\le6,\quad \sum_i |A_i|=49,\quad
  |B_i|=7-|A_i|,\quad A_i\cap A_j\ne\varnothing\quad(i\ne j).
\]
The last condition covers the triples through $y$. Since
$\sum_i(|A_i|-3)=4$ and each summand is at most three, the list of
sizes above three is one of $(6,4)$, $(5,5)$, $(5,4,4)$ and $(4,4,4,4)$.

\lead{Ordering the columns and rows}
Generate the $A_i$ in nonincreasing order of size.
Encode a set $S$ by $\sum_{r\in S}2^r$. For equal sizes take the masks
in nondecreasing order. Within each half, rows with equal prefixes
must put ones before zeros in the next column.

To see that these rules are compatible, minimize the tuple of $A$ masks
lexicographically over all row and point labelings respecting the size
order. Equal-size columns must then be sorted. If two tied rows first
differ with zero in the lower-index row, swapping them decreases this
mask without changing earlier masks. This contradicts minimality.
The rows of $B$ can then be sorted with the point labels fixed.
This argument guarantees at least one representative per marked
link up to isomorphism. It does not require uniqueness.

\lead{Completion}
At each step try all masks satisfying the stated conditions.
If $s$ columns of $A$ remain and the last size was $a$, their remaining
weight must lie between $3s$ and $as$. In either half reject a partial
array if a row exceeds its required size or cannot reach it even with
all remaining columns. For each $A$ enumerate the $B_i$ in the same
point order. When placing $B_i$, compute for each earlier $j$
\[
 e_{ij}=|A_i\cap A_j|+|B_i\cap B_j|-3.
\]
These excesses are nonnegative. At each point the total over all
partners is $7\cdot7-15\cdot3=4$, of which the pair with $y$ uses
$|A_i|-3$. Reject a negative excess or a partial sum above four,
including the contribution from $y$. Later pairs can only increase
these sums. For every earlier pair $j,k$,
require a common row of $i,j,k$ in at least one half.

The program \texttt{links.cpp} visits 304 first halves and 592,784
nodes in the completion searches. With $y$ marked and these ordering rules, exactly one array survives.
It has four pairs of equal columns and eight singletons, including $y$.
The program checks all 560 triples and recounts the supports directly.
Encoding each column by the mask of $A_i$ plus 128 times the mask of
$B_i$, with $y$ last, gives a witness that eight is attained.
\begin{center}\ttfamily
911\quad3251\quad5461\quad6761\quad15374\quad15374\quad6553\quad5797\\
13106\quad13106\quad3907\quad10964\quad10964\quad9704\quad9704\quad127
\end{center}\vspace{-.9\baselineskip}
\end{proof}
\newpage

\section{Cross-check and construction}\label{upper}
\lead{A second enumeration}
In \texttt{verify.py}, choose the $A$ columns of size above three up to row
permutations and permutations within each size. Fill the remaining
row degrees with a multiset of intersecting triples. For a row of
positive remaining degree, choose all remaining triples through it at
once. Each completion specifies such a choice. Subsequent triples must
avoid this row and meet every earlier column.

A triple of multiplicity $m$ meets the other fourteen columns in
$3(7-1)=18$ incidences, at least $14+2(m-1)$, so $m\le3$.
For each $A$, take the least sorted mask list over all $7!$ row
permutations. Both searches give the same 67 lists. For one fixed
representative of each, \texttt{labelled.cpp} keeps all seven $B$ rows
labeled.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Sizes above three & First search, $A$ & Classes of $A$ & Labeled completions\\
\midrule
$6,4$     & 1   & 1  & 0\\
$5,5$     & 2   & 2  & 0\\
$5,4,4$   & 13  & 11 & 0\\
$4,4,4,4$ & 288 & 53 & 5,040\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Only one $A$ class extends. For its fixed representative the 5,040
completions are exactly the $7!$ permutations of the $B$ rows of the
marked solution in Section~2, after aligning the point labels.

\lead{Upper bound}
Each string gives a block, with $\mathtt{A},\ldots,\mathtt{H}$
representing $10,\ldots,17$.
\begin{center}
\ttfamily
3478BCFGH \quad 12569ADEF \quad 3456BCDEG \quad 12349ABCH\\
12789AFGH \quad 13469BCEF \quad 12369ABDG \quad 24569BDEH\\
5678DEFGH \quad 2345ABCDF \quad 12459ACEG \quad 1356ACDEH\\
123456FGH \quad 1578ABCEF \quad 35789ACDG \quad 14789CDEH\\
349ADEFGH \quad 26789BCDF \quad 123678CEG \quad 245678ACH\\
12BCDEFGH \quad 134678ADF \quad 46789ABEG \quad 1356789BH\\
569ABCFGH \quad 2345789EF \quad 124578BDG \quad 2378ABDEH
\end{center}
\noindent
Counting the blocks through each quadruple gives $1{,}650$, $330$,
$385$, $12$ and $3$ quadruples of multiplicities one through five,
respectively. Their sum is $\binom{17}{4}=2{,}380$.

\lead{Verification}
Run \texttt{python3 -B verify.py -{}-full} in the
Zenodo supplement, version 1.0
(DOI \href{https://doi.org/10.5281/zenodo.25512514}{\texttt{10.5281/zenodo.25512514}}) to check the construction and both enumerations.

\lead{AI assistance}
OpenAI ChatGPT and Codex developed the arguments and the example,
wrote and ran the verification programs and drafted the text.

\end{document}